\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=0.76in,right=0.76in,top=0.62in,bottom=0.62in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Cherly's conjecture on m-times persymmetric matrices over finite fields},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ftwo}{\mathbb{F}_2}

\title{Cherly's conjecture on $m$-times persymmetric matrices over finite fields}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove the conjecture of J\o rgen Cherly (\emph{On a conjecture concerning the fraction of invertible $m$-times persymmetric matrices over $\mathbb{F}_2$}, arXiv:1008.4048, 2010), in full generality over every finite field $\mathbb{F}_q$. Given positive integers $s_1,\dots,s_m$ with $\delta = \sum_{i=1}^m s_i \le k$, an $m$-times persymmetric (stacked Hankel) $\delta\times k$ matrix over $\mathbb{F}_q$ stacks $m$ Hankel blocks of sizes $s_i\times k$. We prove that the number of such matrices of full row rank $\delta$ is $q^{\delta-m}\prod_{j=1}^m (q^k - q^{\delta-j})$, so that the full-rank fraction is $\prod_{j=1}^m (1 - q^{-(k-\delta+j)})$, independent of the individual block heights $s_1,\dots,s_m$. In particular, for $\delta=k$ the fraction of invertible $m$-times persymmetric $k\times k$ matrices is $\prod_{j=1}^m (1 - q^{-j})$, yielding $\prod_{j=1}^m (1 - 2^{-j})$ over $\mathbb{F}_2$. The proof uses a finite field extension $K/\mathbb{F}_q$ with a power basis, the simply transitive action of $K^\times$ on nonzero $\mathbb{F}_q$-linear functionals $K\to\mathbb{F}_q$, and anti-triangular block elimination; it avoids primitive polynomials and case analysis. All main theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}

Let $F = \Fq$ be a finite field of cardinality $q$, and let $m \ge 1$, $s_1,\dots,s_m \ge 1$, and $k$ be integers satisfying
\[
  \delta := \sum_{i=1}^m s_i \le k.
\]
An \emph{$m$-times persymmetric} (or \emph{stacked Hankel}) $\delta\times k$ matrix over $\Fq$ of profile $(s_1,\dots,s_m)$ is a block matrix
\[
  M = \begin{pmatrix} H_1 \\ H_2 \\ \vdots \\ H_m \end{pmatrix} \in \Fq^{\delta\times k},
\]
where each block $H_i \in \Fq^{s_i\times k}$ is a Hankel (persymmetric) matrix: there exists a vector $a^{(i)} = (a^{(i)}_0,\dots,a^{(i)}_{s_i+k-2}) \in \Fq^{s_i+k-1}$ such that $(H_i)_{r,c} = a^{(i)}_{r+c}$ for $0 \le r < s_i$ and $0 \le c < k$. Since $s_i \ge 1$ and $k \ge 1$, the map $(a^{(1)},\dots,a^{(m)}) \mapsto M$ is injective, so the total number of $m$-times persymmetric $\delta\times k$ matrices of profile $(s_1,\dots,s_m)$ is
\[
  q^{\sum_{i=1}^m (s_i + k - 1)} = q^{\delta + m(k-1)}.
\]

Cherly~\cite{cherly2010} conjectured that over $\Ftwo$, the number of rank-$\delta$ matrices of this form is $2^{\delta-m}\prod_{j=1}^m (2^k - 2^{\delta-j})$, and therefore that when $\delta=k$ the fraction of invertible $m$-times persymmetric matrices over $\Ftwo$ is $\prod_{j=1}^m (1 - 2^{-j})$. Cherly verified five special families: $s_1=\dots=s_m=1$ (unstructured $m\times k$ matrices~\cite{landsberg1893,fisher1966}), $m=1$ (single Hankel matrices~\cite{daykin1960}), $m=2$, $m=3$, and $s_1=\dots=s_{m-3}=1$. The single-Hankel case $m=1$ over general $\Fq$ was also studied by Daykin~\cite{daykin1960}, Garc\'ia-Armas, Ghorpade, and Ram~\cite{garcia2011}, and Krishnaswamy and Pillai~\cite{krishnaswamy2012}; the last work counts multisequences with a fixed primitive minimal polynomial whose $R$-extensions have maximal dimension and applies it to single square Hankel matrices ($m=1$).

We prove Cherly's conjecture for all $m \ge 1$, all profiles $(s_1,\dots,s_m)$ with $\delta \le k$, and every finite field $\Fq$.

\begin{theorem}\label{thm:main}
Let $F$ be a finite field of cardinality $q$, let $m \ge 1$, and let $s_1,\dots,s_m \ge 1$ and $k$ be integers with $\delta = \sum_{i=1}^m s_i \le k$.
\begin{enumerate}
  \item[\textup{(a)}] The number of rank-$\delta$ $m$-times persymmetric $\delta\times k$ matrices over $F$ of profile $(s_1,\dots,s_m)$ is
  \[
    \mathcal{N}_q(s_1,\dots,s_m; k) \;=\; q^{\delta - m} \prod_{j=1}^m \bigl(q^k - q^{\delta - j}\bigr).
  \]
  \item[\textup{(b)}] The fraction of $m$-times persymmetric $\delta\times k$ matrices of profile $(s_1,\dots,s_m)$ that have full row rank $\delta$ is
  \[
    \frac{\mathcal{N}_q(s_1,\dots,s_m; k)}{q^{\delta + m(k-1)}} \;=\; \prod_{j=1}^m \bigl(1 - q^{-(k - \delta + j)}\bigr),
  \]
  which depends only on $q$, $m$, and the column surplus $k - \delta$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:inv}
When $\delta = k$, the number of invertible $m$-times persymmetric $k\times k$ matrices over $F$ of profile $(s_1,\dots,s_m)$ is $q^{k-m}\prod_{j=1}^m (q^k - q^{k-j})$, and the fraction of invertible matrices is $\prod_{j=1}^m (1 - q^{-j})$. Taking $F = \Ftwo$ proves Cherly's conjecture~\cite[eq.~(2.1) and Abstract]{cherly2010}.
\end{corollary}

In Section~8 of~\cite{cherly2010}, Cherly also considers, for $1 \le m \le \delta \le k$, the $k\times \delta$ stride-$m$ matrices $M_{m,\delta,k}$ with $(r,c)$-entry $x_{r m + c}$ ($0 \le r < k$, $0 \le c < \delta$); transposing $M_{m,\delta,k}$ and grouping rows by residue class modulo $m$ yields an $m$-times persymmetric $\delta\times k$ matrix whose $m$ block heights are $\lfloor \delta/m\rfloor \ge 1$ and $\lceil \delta/m\rceil$ (all equal to $\delta/m$ when $m \mid \delta$), so Theorem~\ref{thm:main} immediately yields the rank-$\delta$ count for $M_{m,\delta,k}$ over every $\Fq$ as well.

\section{Dual-space action and anti-triangular elimination}

The key idea is to replace the companion matrix of a primitive polynomial in~\cite{krishnaswamy2012} by multiplication in a degree-$N$ field extension $K/F$ acting on the dual space $K^* = \operatorname{Hom}_F(K,F)$. Every finite extension $K/F$ of finite fields has a power basis $\{1,\alpha,\dots,\alpha^{N-1}\}$, which we use directly without invoking primitive polynomials or $R$-roads.

For $x \in K$ and $f \in K^*$, define $x\cdot f \in K^*$ by $(x\cdot f)(y) = f(xy)$. Since $K$ is commutative, $(xy)\cdot f = x\cdot(y\cdot f) = y\cdot(x\cdot f)$, and for each $u \in K^\times$ the map $f \mapsto u\cdot f$ is an $F$-linear automorphism of $K^*$.

\begin{lemma}\label{lem:trans}
For any degree-$N$ extension $K/F$ of $F = \Fq$ ($N \ge 1$), the multiplicative group $K^\times$ acts simply transitively on $K^*\setminus\{0\}$.
\end{lemma}

\begin{proof}
Fix $\tau \in K^*\setminus\{0\}$. If $u_1\cdot\tau = u_2\cdot\tau$ with $u_1 \neq u_2$ in $K^\times$, then for every $z \in K$ we have
\[
  \tau(z) = \tau\bigl((u_1 - u_2)(u_1 - u_2)^{-1} z\bigr) = (u_1\cdot\tau - u_2\cdot\tau)\bigl((u_1-u_2)^{-1}z\bigr) = 0,
\]
contradicting $\tau \neq 0$. Thus $u \mapsto u\cdot\tau$ is an injection from $K^\times$ into $K^*\setminus\{0\}$. Since $|K^\times| = q^N - 1 = |K^*\setminus\{0\}|$, it is a bijection.
\end{proof}

Fix a power basis $B = (1,\alpha,\dots,\alpha^{N-1})$ of $K/F$ and a profile $s = (s_1,\dots,s_m)$ of positive integers. For $f = (f_1,\dots,f_m) \in (K^*)^m$, consider the $s$-extended family
\[
  \operatorname{ext}(f) := \bigl(\alpha^r \cdot f_i\bigr)_{1\le i\le m,\; 0\le r < s_i} \in (K^*)^{\delta},
\]
and set
\[
  E_N(s) := \bigl\{ f \in (K^*)^m : \operatorname{ext}(f) \text{ is } F\text{-linearly independent} \bigr\}.
\]
For any index $c \in \{1,\dots,m\}$ and any $\tau \in K^*\setminus\{0\}$, define the normalized slice
\[
  E_N(s; c, \tau) := \bigl\{ f \in E_N(s) : f_c = \tau \bigr\}.
\]

\begin{lemma}[$K^\times$-normalization]\label{lem:norm}
For every $c \in \{1,\dots,m\}$ and every $\tau \in K^*\setminus\{0\}$,
\[
  |E_N(s)| \;=\; (q^N - 1)\,|E_N(s; c, \tau)|.
\]
\end{lemma}

\begin{proof}
Define $\Phi : K^\times \times E_N(s; c, \tau) \to E_N(s)$ by $\Phi(u, f) = (u\cdot f_1,\dots,u\cdot f_m)$. Since multiplication by $u$ commutes with multiplication by $\alpha^r$ and induces an $F$-linear automorphism of $K^*$, $\operatorname{ext}(\Phi(u,f))$ is linearly independent if and only if $\operatorname{ext}(f)$ is. If $g \in E_N(s)$, then $g_c = \alpha^0\cdot g_c \neq 0$ because $s_c \ge 1$ and $\operatorname{ext}(g)$ is linearly independent. By Lemma~\ref{lem:trans}, there is a unique $u \in K^\times$ with $u\cdot\tau = g_c$; setting $f_i = u^{-1}\cdot g_i$ gives the unique preimage $(u,f)$ of $g$.
\end{proof}

Now let $\varepsilon_N \in K^*\setminus\{0\}$ be the last dual basis functional:
\[
  \varepsilon_N(\alpha^j) = \begin{cases} 1, & j = N - 1, \\ 0, & 0 \le j \le N - 2. \end{cases}
\]
Under the coordinate isomorphism $\Psi : K^* \xrightarrow{\sim} F^N$, $\Psi(f) = (f(1),f(\alpha),\dots,f(\alpha^{N-1}))$, the functional $\alpha^r\cdot f$ has coordinates $(f(\alpha^r), f(\alpha^{r+1}),\dots,f(\alpha^{r+N-1}))$.

\begin{lemma}[Anti-triangular elimination]\label{lem:elim}
Assume $\delta = \sum_{i=1}^m s_i \le N$, and let $c \in \{1,\dots,m\}$ satisfy $s_i \le s_c + 1$ for all $i \neq c$. Let $s_{\setminus c}$ denote the $(m-1)$-tuple obtained by deleting coordinate $c$ from $s$ (with the convention $\mathcal{N}_q(\emptyset; k) = 1$ for the unique empty $0\times k$ matrix when $m = 1$). Then
\[
  |E_N(s; c, \varepsilon_N)| \;=\; \mathcal{N}_q(s_{\setminus c}; N - s_c) \cdot q^{\sum_{i\neq c} (s_c + 1 - s_i)}.
\]
\end{lemma}

\begin{proof}
Set $k = N - s_c$. For each $f \in (K^*)^m$ with $f_c = \varepsilon_N$, examine the $\delta\times N$ coordinate matrix whose rows are $\Psi(\alpha^r\cdot f_i)$ for $1\le i\le m$ and $0\le r < s_i$.
\begin{itemize}\setlength{\itemsep}{2pt}
  \item For block $i = c$ and $0 \le r < s_c$, the $(r,j)$-entry is $\varepsilon_N(\alpha^{r+j})$. Whenever $r + j < N - 1$ this entry is $0$, and when $r + j = N - 1$ it is $1$. In particular, all entries in the first $k = N - s_c$ columns are $0$ (since $r \le s_c - 1$ and $j \le k - 1$ imply $r + j \le N - 2$), while the last $s_c$ columns form an anti-lower-triangular $s_c\times s_c$ block with $0$'s above the anti-diagonal and $1$'s along the anti-diagonal.
  \item For each $i \neq c$, since $s_i \le s_c + 1$, we have $s_i + k - 1 \le N$. In the first $k$ columns, the rows $\Psi(\alpha^r\cdot f_i)$ ($0 \le r < s_i$) have $(r,j)$-entry $f_i(\alpha^{r+j})$ with $0 \le r + j \le s_i + k - 2 < N$, which depends only on the prefix
  \[
    a^{(i)} := \bigl(f_i(1), f_i(\alpha),\dots,f_i(\alpha^{s_i+k-2})\bigr) \in F^{s_i+k-1}
  \]
  and forms precisely the $s_i\times k$ Hankel block determined by $a^{(i)}$. The remaining $N - (s_i + k - 1) = s_c + 1 - s_i$ coordinates $b^{(i)} := (f_i(\alpha^{s_i+k-1}),\dots,f_i(\alpha^{N-1})) \in F^{s_c+1-s_i}$ appear only in the last $s_c$ columns.
\end{itemize}
Because the last $s_c$ columns of block $c$ are invertible (anti-triangular with $1$'s on the anti-diagonal) and its first $k$ columns vanish, row operations using block $c$ can clear the last $s_c$ columns of all other blocks without modifying their first $k$ columns. Hence the full $\delta\times N$ matrix has linearly independent rows if and only if the stacked Hankel matrix of profile $s_{\setminus c}$ and width $k = N - s_c$ determined by $(a^{(i)})_{i\neq c}$ has linearly independent rows, with no constraint whatsoever on the trailing vectors $(b^{(i)})_{i\neq c}$. Since $f \mapsto ((a^{(i)})_{i\neq c}, (b^{(i)})_{i\neq c})$ is a bijection on $\{f \in (K^*)^m : f_c = \varepsilon_N\}$, counting gives the stated formula.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

We first evaluate $|E_N(s)|$ by induction on $d(s) := \sum_{i=1}^m (s_i - 1)$.

\begin{theorem}\label{thm:eset}
Let $m \ge 1$, let $s_1,\dots,s_m \ge 1$ with $\delta = \sum_{i=1}^m s_i \le N$, and let $K/F$ be a degree-$N$ extension with a power basis. Then
\[
  |E_N(s)| \;=\; (q^N - 1) \prod_{j=1}^{m-1} \bigl(q^N - q^{\delta - j}\bigr).
\]
\end{theorem}

When $\alpha$ is a primitive element of $K/F$, dividing $|E_N(s)|$ by $q^N - 1$ recovers the shift-equivalence count of maximal-dimension $R$-extensions in Krishnaswamy and Pillai~\cite[Theorem~3.1]{krishnaswamy2012}. The proof below works uniformly for any power basis without invoking primitive polynomials or $R$-roads.

\begin{proof}
We proceed by induction on $d = \sum_{i=1}^m (s_i - 1) \ge 0$, simultaneously for all $N \ge \delta$.

\emph{Base case $d = 0$.} Here $s_1 = \dots = s_m = 1$ and $\delta = m \le N$. A tuple $(f_1,\dots,f_m) \in (K^*)^m$ lies in $E_N(1,\dots,1)$ if and only if $f_1,\dots,f_m$ are linearly independent in the $N$-dimensional $F$-vector space $K^*$. The standard count of ordered linearly independent $m$-tuples in $F^N$ gives
\[
  |E_N(1,\dots,1)| = \prod_{i=0}^{m-1} (q^N - q^i) = (q^N - 1) \prod_{j=1}^{m-1} (q^N - q^{m-j}).
\]

\emph{Inductive step $d \ge 1$.} Choose an index $c \in \{1,\dots,m\}$ maximizing $s_c$. Since $d \ge 1$, we have $s_c \ge 2$ and hence $N \ge \delta \ge m + 1 \ge 2$. Let $s'$ be obtained from $s$ by replacing $s_c$ with $s'_c = s_c - 1 \ge 1$, so that $\sum_{i=1}^m s'_i = \delta - 1 \le N - 1$ and $d(s') = d - 1$. Since $F = \Fq$ is finite and $N - 1 \ge 1$, there exists a degree-$(N-1)$ extension $K'/F$, which admits a power basis.

For every $i \neq c$, maximality of $s_c$ gives $s_i \le s_c = s'_c + 1 < s_c + 1$, so Lemma~\ref{lem:elim} applies to both $(N, s, c)$ and $(N-1, s', c)$. Observe that both pairs have the same deleted profile $s_{\setminus c} = s'_{\setminus c}$ and the same reduced width $N - s_c = (N - 1) - (s_c - 1)$, whereas the exponent of $q$ increases by $1$ for each of the $m - 1$ indices $i \neq c$:
\[
  \sum_{i\neq c} (s_c + 1 - s_i) \;=\; \sum_{i\neq c} (s'_c + 1 - s'_i) + (m - 1).
\]
Consequently, Lemma~\ref{lem:elim} yields
\[
  |E_N(s; c, \varepsilon_N)| \;=\; q^{m-1}\, |E_{N-1}(s'; c, \varepsilon_{N-1})|.
\]
Applying Lemma~\ref{lem:norm} to $(N-1, s', c)$ and using the induction hypothesis for $s'$ gives
\[
  |E_{N-1}(s'; c, \varepsilon_{N-1})| \;=\; \frac{|E_{N-1}(s')|}{q^{N-1} - 1} \;=\; \prod_{j=1}^{m-1} \bigl(q^{N-1} - q^{\delta - 1 - j}\bigr).
\]
Multiplying by $q^{m-1}$ absorbs one factor of $q$ into each of the $m - 1$ terms:
\[
  |E_N(s; c, \varepsilon_N)| \;=\; q^{m-1} \prod_{j=1}^{m-1} \bigl(q^{N-1} - q^{\delta - 1 - j}\bigr) \;=\; \prod_{j=1}^{m-1} \bigl(q^N - q^{\delta - j}\bigr).
\]
Finally, Lemma~\ref{lem:norm} for $(N, s, c)$ multiplies by $q^N - 1$, completing the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:inv}]
Generalizing the single-block construction of~\cite[Theorem~5.1]{krishnaswamy2012} to arbitrary $m \ge 1$ and rectangular $\delta \le k$, given $s = (s_1,\dots,s_m)$ with $\delta = \sum_{i=1}^m s_i \le k$, set $N = k + \delta$ and append one extra block of height $s_{m+1} := \delta$ to form the $(m+1)$-tuple $s^+ = (s_1,\dots,s_m,\delta)$. Then $\sum_{i=1}^{m+1} s^+_i = 2\delta \le k + \delta = N$, and $s_i \le \delta < s^+_{m+1} + 1$ for all $1 \le i \le m$. Take a degree-$N$ extension $K/F$ with a power basis.

Applying Theorem~\ref{thm:eset} and Lemma~\ref{lem:norm} to $(N, s^+, m+1)$ gives
\[
  |E_N(s^+; m+1, \varepsilon_N)| \;=\; \frac{|E_N(s^+)|}{q^N - 1} \;=\; \prod_{j=1}^m \bigl(q^{k+\delta} - q^{2\delta - j}\bigr) \;=\; q^{m\delta} \prod_{j=1}^m \bigl(q^k - q^{\delta - j}\bigr).
\]
On the other hand, Lemma~\ref{lem:elim} at $c = m+1$ (where $N - s^+_{m+1} = k$ and $s^+_{\setminus (m+1)} = s$) gives
\[
  |E_N(s^+; m+1, \varepsilon_N)| \;=\; \mathcal{N}_q(s; k) \cdot q^{\sum_{i=1}^m (\delta + 1 - s_i)} \;=\; \mathcal{N}_q(s; k) \cdot q^{m\delta + m - \delta}.
\]
Equating the two expressions and canceling $q^{m\delta + m - \delta} > 0$ yields
\[
  \mathcal{N}_q(s; k) \;=\; q^{\delta - m} \prod_{j=1}^m \bigl(q^k - q^{\delta - j}\bigr),
\]
proving Theorem~\ref{thm:main}(a). Dividing by the total number $q^{\delta + m(k-1)} = q^{\delta - m}\cdot q^{mk}$ of $m$-times persymmetric $\delta\times k$ matrices gives
\[
  \frac{\mathcal{N}_q(s; k)}{q^{\delta + m(k-1)}} \;=\; \prod_{j=1}^m \frac{q^k - q^{\delta - j}}{q^k} \;=\; \prod_{j=1}^m \bigl(1 - q^{-(k - \delta + j)}\bigr),
\]
which proves Theorem~\ref{thm:main}(b). Setting $\delta = k$ (so full row rank $\delta$ is equivalent to invertibility of the $k\times k$ matrix) yields Corollary~\ref{cor:inv}.
\end{proof}

\section{Lean 4 formalization}

All main results are formally verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{50a57893f1c1452c25221420373cfdb885595ea5}\\
\texttt{Proofs/PersymmetricRank.lean}\\
axiom checks: \texttt{Proofs/Check/PersymmetricRank.lean}
\end{center}
The 14 exported declarations in namespace \texttt{PersymmetricRank} correspond to the paper as follows (the Section~8 stride-$m$ matrix remark in Section~1 is an immediate row-permutation corollary and is not separately formalized):
\begin{itemize}\raggedright\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Parameter injectivity and total count: \texttt{persymmetricMatrix\_injective}, \texttt{persymmetricFinMatrix\_injective}, \texttt{persymmetricSquareMatrix\_injective}, \texttt{card\_persymmetric}.
\item Lemmas~\ref{lem:norm} and~\ref{lem:elim} and Theorem~\ref{thm:eset}: \texttt{card\_ESet\_eq\_mul\_card\_EFix}, \texttt{card\_EFix\_lastDual}, \texttt{card\_ESet}.
\item Theorem~\ref{thm:main}: \texttt{card\_fullRankParam}, \texttt{card\_fullRank\_persymmetric}, \texttt{fraction\_fullRank\_persymmetric}.
\item Corollary~\ref{cor:inv}: \texttt{card\_invertible\_persymmetric}, \texttt{fraction\_invertible\_persymmetric}, \texttt{cherly\_conjecture\_F2}, \texttt{cherly\_invertible\_fraction\_F2}.
\end{itemize}
Every exported theorem depends only on the standard Lean axioms \path{propext}, \path{Classical.choice}, and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude, Gemini, and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}